\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\Sy}{\mathfrak{S}}
\DeclareMathOperator{\exc}{exc}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\fix}{fix}

\title{\textbf{Order-Independence of the Eulerian--Stirling Polynomial\\
at All Non-Trivial Real Parameters}}

\author{
  Tianyu He\\[0.3em]
  \small Southern University of Science and Technology (SUSTC)\\
  \small \href{mailto:12611201@mail.sustech.edu.cn}{\texttt{12611201@mail.sustech.edu.cn}}
}

\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a finite simple graph $G = (V, E)$ equipped with a linear order $<$ on $V$, Yaqubi and Mirzavaziri (\texttt{arXiv:2612.39302}) introduced the Eulerian--Stirling polynomial
\[
  \E_{G,<}(x, y, t) = \sum_{\sigma \in \Sy(G)} x^{\cyc(\sigma)} y^{\fix(\sigma)} t^{\exc_<(\sigma)},
\]
where $\Sy(G)$ is the set of permutations of $V$ mapping each vertex either to itself or to a neighbor in $G$. They proved that for any real number $t_0 \notin \{0, 1\}$ that is not a zero of any Eulerian polynomial $A_m(t)$ ($m \ge 1$), the specialization $\E_{G,<}(x, 1, t_0)$ is independent of the vertex ordering $<$ if and only if every block of $G$ is complete, and they asked (Question~8.3 of \texttt{arXiv:2612.39302}) whether the same characterization persists when $t_0 \ne -1$ is a zero of an Eulerian polynomial, such as $t_0 = -2 + \sqrt{3}$ for $A_3(t) = 1 + 4t + t^2$.

We answer this question affirmatively in full generality: for \emph{every} real number $t_0 \notin \{0, 1, -1\}$, the polynomial $\E_{G,<}(x, 1, t_0)$ is order-independent if and only if every block of $G$ is complete. Rather than averaging uniformly over all linear orders (which introduces the factor $A_{k-3}(t_0)$), we isolate a single shortest cycle of length $k = m + 3$ through a non-adjacent path $a - b - c$ via a deterministic M\"obius alternating sum over $2^m$ integer-coordinate orderings. On the isolated cycle, the alternating sum satisfies the two-step transfer recurrence $D_{m+2}(t) = t(t-1)\,D_m(t)$, yielding explicit closed forms whose symmetrized values vanish for no $t_0 \in \R \setminus \{0, 1, -1\}$. The entire proof has been formally verified in Lean~4 with Mathlib using only the standard axioms.
\end{abstract}



\section{Introduction}

Let $G = (V, E)$ be a finite simple graph with $n = |V|$ vertices, and let $<$ be a linear order on $V$. Following Barghi~\cite{Barghi} and Yaqubi--Mirzavaziri~\cite{YM26}, a permutation $\sigma$ of $V$ is \emph{supported by} $G$ if for every $v \in V$, either $\sigma(v) = v$ or $\{v, \sigma(v)\} \in E$. Denote by $\Sy(G)$ the set of all permutations supported by $G$. For $\sigma \in \Sy(G)$, let $\cyc(\sigma)$ denote the number of cycles of $\sigma$ (fixed points included), let $\fix(\sigma) = |\{v \in V : \sigma(v) = v\}|$ be its number of fixed points, and let
\[
  \exc_<(\sigma) = |\{v \in V : v < \sigma(v)\}|
\]
be its number of \emph{excedances} with respect to $<$. The \emph{Eulerian--Stirling polynomial} of the ordered graph $(G, <)$ is defined in~\cite{YM26} as
\[
  \E_{G,<}(x, y, t) = \sum_{\sigma \in \Sy(G)} x^{\cyc(\sigma)} y^{\fix(\sigma)} t^{\exc_<(\sigma)}
\]
(with $\E = 1$ when $V = \emptyset$). A specialization of $\E_{G,<}$ is called \emph{order-independent} if it takes the same value for all linear orders $<$ on $V$.

Recall that a \emph{block} of $G$ is a maximal connected subgraph of $G$ without a cut vertex, and $G$ is a \emph{block graph}~\cite{Harary} if every block of $G$ is a complete graph. Denote by $A_m(t) = \sum_{\pi \in \Sy_m} t^{\exc(\pi)}$ the $m$-th Eulerian polynomial~\cite{FS}, normalized so that $A_0(t) = A_1(t) = 1$, $A_2(t) = 1 + t$, and $A_3(t) = 1 + 4t + t^2$. In~\cite{YM26}, Yaqubi and Mirzavaziri characterized when the full polynomial $\E_{G,<}(x, y, t)$, its evaluations at positive real $t_0 \ne 1$, and its evaluation at $t_0 = -1$ are order-independent:
\begin{itemize}[leftmargin=2em]
  \item For $t_0 > 0$ with $t_0 \ne 1$, even the single number $\E_{G,<}(x_0, y_0, t_0)$ (for fixed $x_0, y_0 > 0$) is order-independent if and only if every block of $G$ is complete~\cite[Theorem~4.3]{YM26}.
  \item At $t_0 = -1$, $\E_{G,<}(x, 1, -1)$ is order-independent if and only if every block of $G$ is complete or an odd cycle~\cite[Theorem~7.3]{YM26}.
  \item For negative $t_0 \ne -1$, the authors proved~\cite[Proposition~8.2]{YM26} that if $t_0 \notin \{0, 1\}$ is not a zero of any Eulerian polynomial $A_1, A_2, A_3, \dots$, then $\E_{G,<}(x, 1, t_0)$ is order-independent if and only if every block of $G$ is complete.
\end{itemize}
The proof of~\cite[Proposition~8.2]{YM26} averages the four-order difference identity (\cite[Lemma~4.1]{YM26}) uniformly over all linear orders on $(V \setminus \{a, b, c\}) \cup \{z\}$, yielding a leading coefficient proportional to $A_{k-3}(t_0)$ where $k \ge 4$ is the shortest length of a cycle containing a non-adjacent $2$-path $a - b - c$. When $t_0$ is a root of $A_{k-3}$, this uniform average vanishes identically. Accordingly, Yaqubi and Mirzavaziri posed the following open problem~\cite[Section~8, Question~8.3]{YM26}:
\begin{quote}
  \emph{Does the conclusion of Proposition~8.2 remain true when $t_0 \ne -1$ is a zero of an Eulerian polynomial, for instance for $t_0 = -2 + \sqrt{3}$, a zero of $A_3$?}
\end{quote}

Our main result resolves this question affirmatively in complete generality.

\begin{theorem}\label{thm:main}
Let $G = (V, E)$ be a finite simple graph, and let $t_0 \in \R \setminus \{0, 1, -1\}$. Then the polynomial $\E_{G,<}(x, 1, t_0) \in \R[x]$ is order-independent if and only if every block of $G$ is complete.
\end{theorem}

By Frobenius's classical theorem~\cite{Frobenius1910}, every root of every Eulerian polynomial $A_m(t)$ ($m \ge 2$) is real and negative. Thus Theorem~\ref{thm:main} settles~\cite[Question~8.3]{YM26} for all roots $t_0 \ne -1$ of all Eulerian polynomials simultaneously.

\begin{corollary}\label{cor:sqrt3}
Let $t_0 \ne -1$ be any zero of an Eulerian polynomial $A_m(t)$ ($m \ge 1$); in particular, let $t_0 = -2 + \sqrt{3}$, a zero of $A_3(t) = 1 + 4t + t^2$. For every finite simple graph $G$, $\E_{G,<}(x, 1, t_0)$ is order-independent if and only if every block of $G$ is complete.
\end{corollary}

\begin{remark}\label{rem:extensions}
Two immediate extensions follow without changing the proof.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Over $\C$, the exact non-vanishing condition in Proposition~\ref{prop:sym-nonzero} requires only that $t_0 \ne 0$, $t_0 \ne 1$, and $t_0$ is not a root of unity (specifically $t_0 \ne -1$ when $m = 2$, and $1 + (-1)^r t_0^{r-1} \ne 0$ for $m = 2r \ge 4$ or $1 + (-1)^{r+1} t_0^{r-1} \ne 0$ for $m = 2r + 1 \ge 3$). Notice also that for even cycles ($k = 2r + 4$, $m = 2r + 1$), the expression $1 + (-1)^{r+1} (-1)^{r-1} = 2 \ne 0$ remains nonzero even at $t_0 = -1$, consistent with~\cite[Theorem~7.3]{YM26}.
  \item Replacing the coefficient of $x^{n - k + 1}$ at $y = 1$ with the coefficient of $y^{n - k}$ at any fixed $x_0 \ne 0$ yields the identical characterization for $\E_{G,<}(x_0, y, t_0)$.
\end{enumerate}
\end{remark}

\paragraph{Overview of the proof.}
For sufficiency (Section~\ref{sec:suff}), we give a short direct bijective proof via orbit-wise conjugation by order isomorphisms, avoiding any enumeration of cliques or Eulerian polynomials. For necessity (Sections~\ref{sec:cycles}--\ref{sec:chain}), suppose $G$ has a non-complete block and choose a shortest cycle $C^* = (a, b, c, v_0, \dots, v_{m-1}, a)$ of length $k = m + 3 \ge 4$ through a path $a - b - c$ with $ac \notin E$. Minimality of $k$ implies that the path $c - v_0 - \dots - v_{m-1} - a$ is chordless, so $C^*$ is the \emph{unique} length-$k$ cycle through $a - b - c$ supported on $V(C^*)$. Applying the four-order difference identity to any valid key assignment reduces order-independence to a sum over all length-$k$ cycles through $a - b - c$. The cases $m = 1$ and $m = 2$ are immediate because the ascent sum of a $2$-cycle or $3$-cycle is order-invariant. For $m \ge 3$, we introduce $2^m$ explicit integer-coordinate orderings indexed by subsets $S \subseteq \{0, \dots, m - 1\}$, placing $v_i$ at $2i + 3$ when $i \in S$ and at $2i$ when $i \notin S$ (with the contracted slot $\{a, b, c\}$ at $1$ and all vertices outside $V(C^*)$ above $2m + 10$). Every other length-$k$ cycle misses at least one vertex $v_j$, so its contribution cancels pairwise under toggling $j \in S$. The sole surviving cycle $C^*$ produces a signed chain sum $D_m(t_0) + t_0^{m+1} D_m(t_0^{-1})$ whose exact closed form is established by a two-line transfer recurrence and is nonzero for all $t_0 \in \R \setminus \{0, 1, -1\}$.

Every definition and theorem in this paper has been formally verified in Lean~4 (v4.37.1) with Mathlib; Section~\ref{sec:lean} records the complete correspondence and verification audit.

\section{Sufficiency via Orbit-Wise Order Conjugation}\label{sec:suff}

We first prove the ``if'' direction of Theorem~\ref{thm:main}. Our proof simultaneously establishes order-independence of the full three-variable polynomial $\E_{G,<}(x, y, t)$ (cf.~\cite[Proposition~3.2]{YM26}).

\begin{lemma}\label{lem:orbit-clique}
Suppose every block of $G = (V, E)$ is complete. Let $\sigma \in \Sy(G)$. If $u, w \in V$ are distinct vertices in the same cycle (orbit) of $\sigma$, then $\{u, w\} \in E$.
\end{lemma}
\begin{proof}
Since $u \ne w$ lie in the same orbit of $\sigma$, we have $\sigma(u) \ne u$. Let $O = \{\sigma^r(u) : r \in \Z\}$ be this orbit, and define the subgraph $H$ of $G$ with vertex set $O$ and edges $\{x, \sigma(x)\}$ for $x \in O$ (these are edges of $G$ because $\sigma \in \Sy(G)$ and $\sigma$ has no fixed points on $O$). Clearly $H$ is connected.

We claim that $H$ has no cut vertex. Let $v \in V$. If $v \notin O$, then $H - v = H$ is connected. If $v \in O$, let $\ell = |O| \ge 2$; then the map $r \mapsto \sigma^r(v)$ is a bijection from $\{0, 1, \dots, \ell - 1\}$ onto $O$ with $\sigma^0(v) = v$. For any two vertices $x = \sigma^i(v)$ and $y = \sigma^j(v)$ in $O \setminus \{v\}$ with $1 \le i \le j \le \ell - 1$, the path
\[
  \sigma^i(v) - \sigma^{i+1}(v) - \dots - \sigma^j(v)
\]
lies entirely in $H - v$. Thus $H - v$ is connected for every $v \in V$.

Since $G$ is finite, the set of connected subgraphs containing $H$ without a cut vertex is finite and nonempty, so it has a maximal element $B \supseteq H$. By definition, $B$ is a block of $G$. Since every block of $G$ is complete and $u, w \in O \subseteq V(B)$ are distinct, $\{u, w\} \in E(B) \subseteq E$.
\end{proof}

\begin{proposition}\label{prop:suff}
If every block of $G$ is complete, then for any two linear orders $<_1, <_2$ on $V$ and any $t_0 \in \R$, we have $\E_{G,<_1}(x, 1, t_0) = \E_{G,<_2}(x, 1, t_0)$ (and indeed $\E_{G,<_1}(x, y, t) = \E_{G,<_2}(x, y, t)$).
\end{proposition}
\begin{proof}
For each finite subset $O \subseteq V$, let $\psi_O : (O, <_1|_O) \xrightarrow{\sim} (O, <_2|_O)$ be the unique order-preserving bijection between the two restrictions on $O$. Note that $\psi_O^{-1}$ is the unique order-preserving bijection from $(O, <_2|_O)$ to $(O, <_1|_O)$.

Given $\sigma \in \Sy(G)$, partition $V$ into the orbits of $\sigma$, and define a permutation $\psi_\sigma$ of $V$ by setting $\psi_\sigma(v) = \psi_{O(v)}(v)$, where $O(v)$ is the orbit of $v$ under $\sigma$. Put
\[
  \Phi_{<_1, <_2}(\sigma) := \psi_\sigma \circ \sigma \circ \psi_\sigma^{-1}.
\]
We check four properties of $\tau := \Phi_{<_1, <_2}(\sigma)$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Same orbits and cycle count:} Because $\psi_\sigma$ maps each orbit $O$ of $\sigma$ bijectively onto itself, $\tau$ has the exact same orbits as $\sigma$. Since $\tau$ is conjugate to $\sigma$ in $\Sy(V)$, we have $\cyc(\tau) = \cyc(\sigma)$ and $\fix(\tau) = \fix(\sigma)$.
  \item \emph{Graph support:} For every $v \in V$, $v$ and $\tau(v)$ lie in the same orbit of $\tau$, hence in the same orbit of $\sigma$. If $\tau(v) \ne v$, Lemma~\ref{lem:orbit-clique} implies $\{v, \tau(v)\} \in E$. Thus $\tau \in \Sy(G)$.
  \item \emph{Excedance preservation:} For any $u \in V$, $u$ and $\sigma(u)$ lie in the same orbit $O = O(u)$, on which $\psi_\sigma = \psi_O$ is strictly order-preserving from $<_1$ to $<_2$. Writing $v = \psi_\sigma(u)$, we have
  \[
    v <_2 \tau(v) \iff \psi_O(u) <_2 \psi_O(\sigma(u)) \iff u <_1 \sigma(u).
  \]
  Since $\psi_\sigma$ is a bijection on $V$, it follows that $\exc_{<_2}(\tau) = \exc_{<_1}(\sigma)$.
  \item \emph{Bijectivity:} Because $\tau$ and $\sigma$ share the exact same orbits, the analogous permutation for $(<_2, <_1)$ satisfies $\psi_\tau = \psi_\sigma^{-1}$, whence
  \[
    \Phi_{<_2, <_1}(\Phi_{<_1, <_2}(\sigma)) = \psi_\sigma^{-1} \circ (\psi_\sigma \circ \sigma \circ \psi_\sigma^{-1}) \circ \psi_\sigma = \sigma.
  \]
\end{enumerate}
Hence $\Phi_{<_1, <_2} : \Sy(G) \to \Sy(G)$ is a bijection preserving $\cyc$, $\fix$, and mapping $\exc_{<_1}$ to $\exc_{<_2}$, which proves $\E_{G,<_1}(x, y, t) = \E_{G,<_2}(x, y, t)$.
\end{proof}

\section{Minimal Cycles and the Four-Order Reduction}\label{sec:cycles}

We now begin the proof of necessity. Suppose $G = (V, E)$ has a block that is not complete.

\begin{definition}\label{def:tail}
Given distinct vertices $a, b, c \in V$, a \emph{cycle tail} for $(a, b, c)$ in $G$ is a nonempty list $L = (v_0, v_1, \dots, v_{m-1})$ of vertices ($m \ge 1$) such that the $m + 3$ vertices $a, b, c, v_0, \dots, v_{m-1}$ are pairwise distinct and the sequence $(c, v_0, v_1, \dots, v_{m-1}, a)$ is a path in $G$ (i.e., consecutive vertices are adjacent in $G$).
\end{definition}

When $ab, bc \in E$, a cycle tail $L$ of length $m$ corresponds precisely to a simple cycle $(a, b, c, v_0, \dots, v_{m-1}, a)$ of length $k = m + 3$ containing the path $a - b - c$.

\begin{lemma}[cf.~{\cite[Lemma~4.2]{YM26}}]\label{lem:path}
If some block of $G$ is not complete, then there exist vertices $a, b, c \in V$ with $ab, bc \in E$ and $ac \notin E$ that admit a cycle tail $L$ in $G$.
\end{lemma}
\begin{proof}
Let $B$ be a non-complete block of $G$. First, $B$ is an induced subgraph of $G$: adding all edges of $G$ with both endpoints in $V(B)$ preserves connectivity and the absence of cut vertices, so maximality of $B$ forces every such edge to belong to $B$. Choose $x, y \in V(B)$ with $x \ne y$ and $xy \notin E(B)$, and take a shortest path in $B$ from $x$ to $y$. Its length is at least $2$; let $a, b, c$ be its first three vertices. Then $a, b, c \in V(B)$ are pairwise distinct, $ab, bc \in E(B) \subseteq E$, and $ac \notin E(B)$ (otherwise we could shortcut the shortest path), whence $ac \notin E$ because $B$ is induced. Since $B$ has no cut vertex, $B - b$ contains a simple path from $c$ to $a$; deleting its endpoints $c$ and $a$ gives a list $L$ that is nonempty (as $ac \notin E$) and satisfies Definition~\ref{def:tail}.
\end{proof}

Choose a cycle tail $L^* = (v_0, \dots, v_{m-1})$ for $(a, b, c)$ of \emph{minimum length} $m \ge 1$. Write $\mathcal{C}_m$ for the set of all cycle tails $f = (f_0, \dots, f_{m-1}) \in V^m$ of length $m$ for $(a, b, c)$. Notice that $L^* \in \mathcal{C}_m$, so $|\mathcal{C}_m| \ge 1$.

\begin{lemma}[Chordlessness and vertex-set uniqueness]\label{lem:unique}
Let $a, b, c \in V$ satisfy $ac \notin E$, and let $L^* = (v_0, \dots, v_{m-1})$ be a cycle tail for $(a, b, c)$ of minimum length $m \ge 1$. Write $P = (u_0, u_1, \dots, u_{m+1}) := (c, v_0, \dots, v_{m-1}, a)$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For all $0 \le i, j \le m + 1$ with $j \ge i + 2$, we have $\{u_i, u_j\} \notin E$.
  \item If $L' \in \mathcal{C}_m$ satisfies $\{v : v \in L'\} \subseteq \{v_0, \dots, v_{m-1}\}$, then $L' = L^*$.
  \item Equivalently, for every $L' \in \mathcal{C}_m$ with $L' \ne L^*$, there exists $j \in \{0, \dots, m - 1\}$ such that $v_j$ does not appear in $L'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Suppose $\{u_i, u_j\} \in E$ with $j \ge i + 2$. If $(i, j) = (0, m + 1)$, this says $\{c, a\} \in E$, contradicting $ac \notin E$. Otherwise, the shortcut path
\[
  Q = (c = u_0, u_1, \dots, u_i, u_j, u_{j+1}, \dots, u_{m+1} = a)
\]
has distinct vertices, avoids $b$, has length $|Q| - 1 = (m + 1) - (j - i - 1) \ge 2$ (as $(i, j) \ne (0, m + 1)$), and satisfies $|Q| - 2 = m - (j - i - 1) < m$. Removing its endpoints $c$ and $a$ yields a cycle tail for $(a, b, c)$ strictly shorter than $L^*$, a contradiction.

(ii) Write $L' = (w_0, \dots, w_{m-1})$. We prove by strong induction on $i \in \{0, \dots, m - 1\}$ that $w_i = v_i$. Since $w_i \in \{v_0, \dots, v_{m-1}\}$, there is an index $j \in \{0, \dots, m - 1\}$ with $w_i = v_j$. We cannot have $j < i$, because the induction hypothesis gives $w_j = v_j = w_i$, contradicting distinctness of $L'$. If $j > i$, then for $i = 0$ the edge $\{c, w_0\} = \{u_0, u_{j+1}\}$ contradicts~(i) since $j + 1 \ge 2$, while for $i \ge 1$ the edge $\{w_{i-1}, w_i\} = \{u_i, u_{j+1}\}$ (using $w_{i-1} = v_{i-1} = u_i$) contradicts~(i) since $j + 1 \ge i + 2$. Thus $j = i$ and $w_i = v_i$.

(iii) Both $L'$ and $L^*$ have $m$ distinct vertices, so if every $v_j$ appeared in $L'$, their vertex sets would coincide, forcing $L' = L^*$ by~(ii).
\end{proof}

Next, we formalize the integer-coordinate realization of the four-order differencing lemma~\cite[Lemma~4.1]{YM26}.

\begin{definition}\label{def:valid-base}
A map $\mathrm{base} : V \to \N$ is \emph{valid} (for $a, b, c$) if $\mathrm{base}(v) \ne 1$ for all $v \notin \{a, b, c\}$ and $\mathrm{base}$ is injective on $V \setminus \{a, b, c\}$. Define the collapsed key $\mathrm{base}_z : V \to \N$ by $\mathrm{base}_z(v) = 1$ for $v \in \{a, b, c\}$ and $\mathrm{base}_z(v) = \mathrm{base}(v)$ otherwise.
\end{definition}

Given a valid map $\mathrm{base}$ and any triple $(r_a, r_b, r_c)$ that is a permutation of $(10, 11, 12)$, define $\mathrm{key}_{r_a, r_b, r_c} : V \to \N$ by
\[
  \mathrm{key}_{r_a, r_b, r_c}(v) =
  \begin{cases}
    r_a & \text{if } v = a, \\
    r_b & \text{if } v = b, \\
    r_c & \text{if } v = c, \\
    10\,\mathrm{base}(v) & \text{otherwise.}
  \end{cases}
\]
Because $\mathrm{base}(v) \ne 1$ outside $\{a, b, c\}$, we have $10\,\mathrm{base}(v) \in \{0, 20, 30, \dots\}$, which is disjoint from $\{10, 11, 12\}$. Hence $\mathrm{key}_{r_a, r_b, r_c}$ is injective and induces a linear order on $V$. Moreover, whenever $u, v \in V$ are not both in $\{a, b, c\}$, we have
\begin{equation}\label{eq:key-outside}
  \mathrm{key}_{r_a, r_b, r_c}(u) < \mathrm{key}_{r_a, r_b, r_c}(v) \iff \mathrm{base}_z(u) < \mathrm{base}_z(v).
\end{equation}
Denote by $<_{abc}, <_{bac}, <_{cab}, <_{cba}$ the linear orders induced by $(r_a, r_b, r_c) = (10, 11, 12)$, $(11, 10, 12)$, $(11, 12, 10)$, and $(12, 11, 10)$, respectively.

Let $T(a, b, c) := \{\sigma \in \Sy(G) : (\sigma(a) = b \text{ and } \sigma(b) = c) \text{ or } (\sigma(c) = b \text{ and } \sigma(b) = a)\}$. For any valid $\mathrm{base}$ and any $\sigma \in \Sy(G)$, define
\[
  e_{\mathrm{out}}(\mathrm{base}, \sigma) := \bigl|\{v \in V : \{v, \sigma(v)\} \not\subseteq \{a, b, c\} \text{ and } \mathrm{base}_z(v) < \mathrm{base}_z(\sigma(v))\}\bigr|.
\]
For a cycle tail $f = (f_0, \dots, f_{m-1}) \in \mathcal{C}_m$, define the cyclic sequence $(s_0, s_1, \dots, s_m) := (1, \mathrm{base}(f_0), \dots, \mathrm{base}(f_{m-1}))$ and its number of cyclic ascents
\[
  d(\mathrm{base}, f) := \bigl|\{i \in \{0, \dots, m\} : s_i < s_{(i + 1) \bmod (m + 1)}\}\bigr|.
\]

\begin{proposition}\label{prop:reduction}
Assume $ab, bc \in E$, $ac \notin E$, and $m \ge 1$ is the minimum length of a cycle tail for $(a, b, c)$. If $t_0 \in \R \setminus \{1\}$ and $\E_{G,<}(x, 1, t_0)$ is order-independent, then for every valid map $\mathrm{base} : V \to \N$,
\begin{equation}\label{eq:tail-sum-zero}
  \sum_{f \in \mathcal{C}_m} \Bigl(t_0^{\,d(\mathrm{base}, f)} + t_0^{\,m + 1 - d(\mathrm{base}, f)}\Bigr) = 0.
\end{equation}
\end{proposition}
\begin{proof}
We split the proof into two steps.

\emph{Step 1 (Four-order difference at degree $n - m - 2$).}
Fix $\sigma \in \Sy(G)$. Because $ac \notin E$, we have $\sigma(a) \ne c$ and $\sigma(c) \ne a$. By~\eqref{eq:key-outside}, all arcs of $\sigma$ with at least one endpoint outside $\{a, b, c\}$ contribute exactly $e_{\mathrm{out}}(\mathrm{base}, \sigma)$ to $\exc_{<_w}(\sigma)$ for every $w \in \{abc, bac, cab, cba\}$. Checking the four remaining possible arcs $a \to b$, $b \to a$, $b \to c$, $c \to b$ directly gives
\begin{align*}
  \exc_{<_{abc}}(\sigma) &= e_{\mathrm{out}}(\mathrm{base}, \sigma) + \mathbf{1}_{\sigma(a)=b} + \mathbf{1}_{\sigma(b)=c}, \\
  \exc_{<_{bac}}(\sigma) &= e_{\mathrm{out}}(\mathrm{base}, \sigma) + \mathbf{1}_{\sigma(b)=a} + \mathbf{1}_{\sigma(b)=c}, \\
  \exc_{<_{cab}}(\sigma) &= e_{\mathrm{out}}(\mathrm{base}, \sigma) + \mathbf{1}_{\sigma(a)=b} + \mathbf{1}_{\sigma(c)=b}, \\
  \exc_{<_{cba}}(\sigma) &= e_{\mathrm{out}}(\mathrm{base}, \sigma) + \mathbf{1}_{\sigma(b)=a} + \mathbf{1}_{\sigma(c)=b}.
\end{align*}
Hence the alternating sum of $t_0^{\exc_{<_w}(\sigma)}$ over $w \in \{abc, bac, cab, cba\}$ factors as
\[
  t_0^{\,e_{\mathrm{out}}(\mathrm{base}, \sigma)}
  \bigl(t_0^{\,\mathbf{1}_{\sigma(a)=b}} - t_0^{\,\mathbf{1}_{\sigma(b)=a}}\bigr)
  \bigl(t_0^{\,\mathbf{1}_{\sigma(b)=c}} - t_0^{\,\mathbf{1}_{\sigma(c)=b}}\bigr).
\]
Since $\sigma$ is a bijection and $a \ne c$, neither $\{\sigma(b) = a, \sigma(b) = c\}$ nor $\{\sigma(a) = b, \sigma(c) = b\}$ can occur simultaneously. Thus the product equals $(t_0 - 1)^2 t_0^{e_{\mathrm{out}}(\mathrm{base}, \sigma)}$ if $\sigma \in T(a, b, c)$, and $0$ otherwise. Summing over all $\sigma \in \Sy(G)$ with $\cyc(\sigma) = n - m - 2$, order-independence makes the alternating sum of the coefficients of $x^{n - m - 2}$ vanish. Dividing by $(t_0 - 1)^2 \ne 0$ gives
\begin{equation}\label{eq:Tmax-zero}
  \sum_{\substack{\sigma \in T(a, b, c) \\ \cyc(\sigma) = n - m - 2}} t_0^{\,e_{\mathrm{out}}(\mathrm{base}, \sigma)} = 0.
\end{equation}

\emph{Step 2 (Bijection with $\mathcal{C}_m \times \{\pm 1\}$).}
For any permutation $\sigma \in \Sy(V)$ containing a nontrivial cycle $\tau$ of length $\ell \ge 2$, every other nontrivial cycle of $\sigma$ has length at least $2$. Counting elements of $V$ across all cycles and fixed points gives
\[
  n = \ell + \sum_{\gamma \ne \tau} |\mathrm{supp}(\gamma)| + \fix(\sigma) \ge \ell + 2\bigl(\cyc(\sigma) - \fix(\sigma) - 1\bigr) + \fix(\sigma),
\]
so $\cyc(\sigma) + \ell \le n + 1$, with equality if and only if $\sigma = \tau$ (every vertex outside $\mathrm{supp}(\tau)$ is fixed).

Now let $\sigma \in T(a, b, c)$ satisfy $\cyc(\sigma) = n - m - 2$. Replacing $\sigma$ by $\sigma^{-1}$ if necessary (which preserves $\Sy(G)$ and $\cyc$), assume $\sigma(a) = b$ and $\sigma(b) = c$, and let $\tau$ be the cycle of $\sigma$ containing $a$. Its length $\ell$ is at least $4$ (since $ac \notin E$), and listing $\tau$ starting at $a, b, c$ yields a cycle tail of length $\ell - 3 \ge m$ by minimality of $m$. Thus $\ell \ge m + 3$. Combined with $\cyc(\sigma) + \ell \le n + 1$ and $\cyc(\sigma) = n - m - 2$, we obtain $\ell = m + 3$ and $\sigma = \tau$.

Consequently, the map sending $(f, +1)$ to the single cycle $(a\ b\ c\ f_0\ \dots\ f_{m-1})$ and $(f, -1)$ to its inverse $(a\ b\ c\ f_0\ \dots\ f_{m-1})^{-1}$ is a bijection from $\mathcal{C}_m \times \{\pm 1\}$ onto $\{\sigma \in T(a, b, c) : \cyc(\sigma) = n - m - 2\}$. For $(f, +1)$, the arcs with an endpoint outside $\{a, b, c\}$ are precisely $c \to f_0 \to \dots \to f_{m-1} \to a$, whose $\mathrm{base}_z$-values follow the cyclic sequence $(1, \mathrm{base}(f_0), \dots, \mathrm{base}(f_{m-1}))$, giving $e_{\mathrm{out}} = d(\mathrm{base}, f)$. Because $\mathrm{base}$ is valid, these $m + 1$ integers are pairwise distinct, so reversing all $m + 1$ arcs for $(f, -1)$ complements the ascent set and gives $e_{\mathrm{out}} = (m + 1) - d(\mathrm{base}, f)$. Substituting this bijection into~\eqref{eq:Tmax-zero} yields~\eqref{eq:tail-sum-zero}.
\end{proof}

\section{The Alternating Chain Sum and Proof of Theorem~\ref{thm:main}}\label{sec:chain}

To defeat arbitrary cancellations among multiple minimal cycles in~\eqref{eq:tail-sum-zero} for $m \ge 3$, we introduce a family of $2^m$ valid key assignments tailored to the chosen shortest tail $L^* = (v_0, \dots, v_{m-1})$.

\subsection{The Chain Coordinates and Two-Step Transfer Recurrence}

For $m \ge 1$ and any subset $S \subseteq \{0, 1, \dots, m - 1\}$, define integer coordinates
\begin{equation}\label{eq:chain-coord}
  c_i(S) :=
  \begin{cases}
    2i + 3 & \text{if } i \in S, \\
    2i     & \text{if } i \notin S,
  \end{cases}
  \qquad (0 \le i \le m - 1).
\end{equation}
Observe that for every $S$:
\begin{itemize}[leftmargin=2em]
  \item $c_i(S) \ne 1$ for all $i$ (since $2i$ is even and $2i + 3 \ge 3$ is odd);
  \item the numbers $c_0(S), \dots, c_{m-1}(S)$ are pairwise distinct (even values $2i$ are distinct, odd values $2i + 3$ are distinct, and even $\ne$ odd);
  \item $c_i(S) < 2m + 10$ for all $i$.
\end{itemize}
Along the $(m + 1)$-cycle with key sequence $(1, c_0(S), c_1(S), \dots, c_{m-1}(S))$, we check every consecutive comparison when $m \ge 2$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{First arc ($1 < c_0(S)$):} Since $c_0(S) \in \{0, 3\}$, we have $1 < c_0(S) \iff 0 \in S$.
  \item \emph{Internal arcs ($c_i(S) < c_{i+1}(S)$ for $0 \le i \le m - 2$):} Comparing $c_i(S) \in \{2i, 2i + 3\}$ with $c_{i+1}(S) \in \{2i + 2, 2i + 5\}$, we have $2i < 2i + 2 < 2i + 3 < 2i + 5$. Thus $c_i(S) < c_{i+1}(S)$ holds \emph{unless} $i \in S$ and $i + 1 \notin S$.
  \item \emph{Closing arc ($c_{m-1}(S) < 1$):} Since $m \ge 2$, we have $c_{m-1}(S) \ge 2(m - 1) \ge 2 > 1$, so the closing arc is \emph{never} ascending.
\end{enumerate}

Motivated by this exact count, define for all $m \ge 1$ and $S \subseteq \{0, \dots, m - 1\}$:
\[
  \delta_m(S) := \mathbf{1}_{0 \in S} + \bigl|\{i \in \{0, \dots, m - 2\} : \neg(i \in S \text{ and } i + 1 \notin S)\}\bigr|.
\]
For $t \in \R$, introduce the directional and symmetrized M\"obius sums:
\[
  D_m(t) := \sum_{S \subseteq \{0, \dots, m - 1\}} (-1)^{|S|} t^{\,\delta_m(S)},
  \qquad
  \mathrm{sym}_m(t) := \sum_{S \subseteq \{0, \dots, m - 1\}} (-1)^{|S|} \bigl(t^{\,\delta_m(S)} + t^{\,m + 1 - \delta_m(S)}\bigr).
\]
Notice that $\delta_m(S) \le m$ for all $S$, so $m + 1 - \delta_m(S) \ge 1$ is always a positive integer.

\begin{lemma}[Two-step transfer recurrence]\label{lem:recurrence}
For every $m \ge 1$ and every $t \in \R$,
\[
  D_{m + 2}(t) = t(t - 1)\,D_m(t).
\]
Consequently, for all $r \ge 1$ and $t \in \R$,
\[
  D_{2r}(t) = t^r (t - 1)^r, \qquad D_{2r + 1}(t) = -t^r (t - 1)^{r + 1}.
\]
\end{lemma}
\begin{proof}
For $k \ge 1$, split $D_k(t) = D_k^{(0)}(t) + D_k^{(1)}(t)$ according to whether $k - 1 \notin S$ or $k - 1 \in S$:
\[
  D_k^{(0)}(t) := \sum_{\substack{S \subseteq \{0, \dots, k - 1\} \\ k - 1 \notin S}} (-1)^{|S|} t^{\,\delta_k(S)},
  \qquad
  D_k^{(1)}(t) := \sum_{\substack{S \subseteq \{0, \dots, k - 1\} \\ k - 1 \in S}} (-1)^{|S|} t^{\,\delta_k(S)}.
\]
Every subset $S \subseteq \{0, \dots, k\}$ is uniquely obtained from its restriction $T = S \cap \{0, \dots, k - 1\}$ together with the bit $b = \mathbf{1}_{k \in S}$. Appending the new element $k$ changes $|S|$ by $+b$ and changes $\delta$ by $+1$ unless $k - 1 \in T$ and $b = 0$:
\begin{itemize}[leftmargin=2em]
  \item For $b = 0$ ($k \notin S$): if $k - 1 \notin T$ then $\delta_{k+1}(S) = \delta_k(T) + 1$, whereas if $k - 1 \in T$ then $\delta_{k+1}(S) = \delta_k(T)$. Hence
  \[
    D_{k + 1}^{(0)}(t) = t\,D_k^{(0)}(t) + D_k^{(1)}(t).
  \]
  \item For $b = 1$ ($k \in S$): the sign flips by $-1$ and the new arc is always ascending ($\delta_{k+1}(S) = \delta_k(T) + 1$). Hence
  \[
    D_{k + 1}^{(1)}(t) = -t\,\bigl(D_k^{(0)}(t) + D_k^{(1)}(t)\bigr) = -t\,D_k(t).
  \]
\end{itemize}
Adding the two identities for $k = m + 1$ and eliminating $D_{m + 1}^{(0)} = D_{m + 1} - D_{m + 1}^{(1)}$ gives
\begin{align*}
  D_{m + 2}(t)
  &= D_{m + 2}^{(0)}(t) + D_{m + 2}^{(1)}(t) \\
  &= t\,D_{m + 1}^{(0)}(t) + D_{m + 1}^{(1)}(t) - t\,D_{m + 1}(t) \\
  &= (1 - t)\,D_{m + 1}^{(1)}(t) \\
  &= (1 - t)(-t\,D_m(t)) = t(t - 1)\,D_m(t).
\end{align*}
For the base cases, directly from the definitions we have $D_1^{(0)}(t) = 1$, $D_1^{(1)}(t) = -t$, so $D_1(t) = 1 - t = -(t - 1)$, and
\[
  D_2(t) = D_2^{(0)}(t) + D_2^{(1)}(t) = (t \cdot 1 - t) - t(1 - t) = t(t - 1).
\]
Induction on $r \ge 1$ immediately yields $D_{2r}(t) = t^r(t - 1)^r$ and $D_{2r+1}(t) = -t^r(t - 1)^{r+1}$.
\end{proof}

\begin{proposition}\label{prop:sym-nonzero}
For every $t \in \R \setminus \{0\}$ and every $r \ge 1$,
\begin{align}
  \mathrm{sym}_{2r}(t)     &= t(1 - t)^r\bigl(1 + (-1)^r t^{r - 1}\bigr), \label{eq:sym-even} \\
  \mathrm{sym}_{2r + 1}(t) &= -t(1 - t)^{r + 1}\bigl(1 + (-1)^{r + 1} t^{r - 1}\bigr). \label{eq:sym-odd}
\end{align}
In particular, $\mathrm{sym}_m(t) \ne 0$ for every integer $m \ge 3$ and every $t \in \R \setminus \{0, 1, -1\}$.
\end{proposition}
\begin{proof}
Since $t \ne 0$ and $\delta_m(S) \le m + 1$, we have $\mathrm{sym}_m(t) = D_m(t) + t^{m + 1} D_m(t^{-1})$.
For $m = 2r$ ($r \ge 1$), Lemma~\ref{lem:recurrence} yields
\[
  t^{2r + 1} D_{2r}(t^{-1}) = t^{2r + 1} \cdot t^{-r}(t^{-1} - 1)^r = t(1 - t)^r,
\]
and writing $t^r(t - 1)^r = (-1)^r t^r (1 - t)^r$ gives
\[
  \mathrm{sym}_{2r}(t) = t(1 - t)^r + (-1)^r t^r (1 - t)^r = t(1 - t)^r \bigl(1 + (-1)^r t^{r - 1}\bigr).
\]
Similarly, for $m = 2r + 1$ ($r \ge 1$),
\[
  t^{2r + 2} D_{2r + 1}(t^{-1}) = -t^{2r + 2} \cdot t^{-r}(t^{-1} - 1)^{r + 1} = -t(1 - t)^{r + 1},
\]
and writing $-t^r(t - 1)^{r+1} = -(-1)^{r+1} t^r (1 - t)^{r+1}$ yields~\eqref{eq:sym-odd}.

Now let $m \ge 3$ and $t \in \R \setminus \{0, 1, -1\}$. Then $t \ne 0$ and $1 - t \ne 0$, and $|t| \ne 1$, so $|t|^k \ne 1$ for every integer $k \ge 1$.
\begin{itemize}[leftmargin=2em]
  \item If $m = 2r$ is even, then $r \ge 2$, so $r - 1 \ge 1$. If $1 + (-1)^r t^{r - 1} = 0$, taking absolute values gives $|t|^{r - 1} = 1$, a contradiction. Thus $\mathrm{sym}_{2r}(t) \ne 0$.
  \item If $m = 2r + 1$ is odd, then $r \ge 1$. For $r = 1$ ($m = 3$), we obtain $\mathrm{sym}_3(t) = -2t(1 - t)^2 \ne 0$. For $r \ge 2$, $r - 1 \ge 1$, so again $1 + (-1)^{r + 1} t^{r - 1} = 0$ would imply $|t|^{r - 1} = 1$, a contradiction. Thus $\mathrm{sym}_{2r + 1}(t) \ne 0$. \qedhere
\end{itemize}
\end{proof}

Table~\ref{tab:chain-sums} illustrates the closed forms of $D_m(t)$ and $\mathrm{sym}_m(t)$ for small values of $m$.

\begin{table}[ht]
\centering
\caption{Directional chain sums $D_m(t)$ and symmetrized sums $\mathrm{sym}_m(t)$ for $1 \le m \le 7$.}
\label{tab:chain-sums}
\smallskip
\begin{tabular}{@{}cccl@{}}
\toprule
$m$ & Cycle length $k = m + 3$ & $D_m(t)$ & $\mathrm{sym}_m(t)$ \\
\midrule
$1$ & $4$ & $-(t - 1)$ & $0$ \quad (handled directly; $d \equiv 1$) \\
$2$ & $5$ & $t(t - 1)$ & $0$ \quad (handled directly; $d \in \{1, 2\}$) \\
$3$ & $6$ & $-t(t - 1)^2$ & $-2t(1 - t)^2$ \\
$4$ & $7$ & $t^2(t - 1)^2$ & $t(1 - t)^2(1 + t)$ \\
$5$ & $8$ & $-t^2(t - 1)^3$ & $-t(1 - t)^3(1 - t) = -t(1 - t)^4$ \\
$6$ & $9$ & $t^3(t - 1)^3$ & $t(1 - t)^3(1 - t^2)$ \\
$7$ & $10$ & $-t^3(t - 1)^4$ & $-t(1 - t)^4(1 + t^2)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Completion of the Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sufficiency is Proposition~\ref{prop:suff}. For necessity, assume that $t_0 \in \R \setminus \{0, 1, -1\}$ and $\E_{G,<}(x, 1, t_0)$ is order-independent, and suppose for contradiction that some block of $G$ is not complete. By Lemma~\ref{lem:path}, there exist $a, b, c \in V$ with $ab, bc \in E$, $ac \notin E$, and a cycle tail of minimum length $m \ge 1$; fix one such shortest tail $L^* = (v_0, \dots, v_{m-1}) \in \mathcal{C}_m$, so $|\mathcal{C}_m| \ge 1$. Fix any injection $\iota : V \hookrightarrow \N$. We consider three cases for $m$.

\medskip
\noindent\textbf{Case 1: $m = 1$ ($k = 4$).}
Define the valid map $\mathrm{base}_0(v) := 2 + \iota(v)$. For every $f = (f_0) \in \mathcal{C}_1$, the $2$-element cyclic sequence $(1, \mathrm{base}_0(f_0))$ consists of two distinct integers, so $d(\mathrm{base}_0, f) = 1$ identically. Proposition~\ref{prop:reduction} gives
\[
  0 = \sum_{f \in \mathcal{C}_1} (t_0^1 + t_0^1) = 2\,|\mathcal{C}_1|\,t_0,
\]
contradicting $|\mathcal{C}_1| \ge 1$ and $t_0 \ne 0$.

\medskip
\noindent\textbf{Case 2: $m = 2$ ($k = 5$).}
With the same valid map $\mathrm{base}_0(v) = 2 + \iota(v)$, for every $f = (f_0, f_1) \in \mathcal{C}_2$ the three integers $1, \mathrm{base}_0(f_0), \mathrm{base}_0(f_1)$ are pairwise distinct. Around a directed $3$-cycle of three distinct integers, neither all $3$ nor $0$ arcs can ascend, so $d(\mathrm{base}_0, f) \in \{1, 2\}$. In either case, $t_0^{\,d(\mathrm{base}_0, f)} + t_0^{\,3 - d(\mathrm{base}_0, f)} = t_0 + t_0^2 = t_0(1 + t_0)$. Proposition~\ref{prop:reduction} yields
\[
  0 = |\mathcal{C}_2|\,t_0(1 + t_0),
\]
contradicting $|\mathcal{C}_2| \ge 1$, $t_0 \ne 0$, and $t_0 \ne -1$.

\medskip
\noindent\textbf{Case 3: $m \ge 3$ ($k \ge 6$).}
For each subset $S \subseteq \{0, \dots, m - 1\}$, define $\mathrm{base}_S : V \to \N$ by
\[
  \mathrm{base}_S(v) :=
  \begin{cases}
    c_i(S)             & \text{if } v = v_i \text{ for some } i \in \{0, \dots, m - 1\}, \\
    2m + 10 + \iota(v) & \text{otherwise},
  \end{cases}
\]
where $c_i(S)$ is given by~\eqref{eq:chain-coord}. Since $c_i(S) < 2m + 10 \le 2m + 10 + \iota(v)$ and the values $c_i(S)$ are pairwise distinct and $\ne 1$, each $\mathrm{base}_S$ is valid. Applying Proposition~\ref{prop:reduction} to $\mathrm{base}_S$, multiplying by $(-1)^{|S|}$, summing over all $2^m$ subsets $S \subseteq \{0, \dots, m - 1\}$, and interchanging the order of summation gives
\begin{equation}\label{eq:mobius-swap}
  0 = \sum_{f \in \mathcal{C}_m} \sum_{S \subseteq \{0, \dots, m - 1\}} (-1)^{|S|}
      \Bigl(t_0^{\,d(\mathrm{base}_S, f)} + t_0^{\,m + 1 - d(\mathrm{base}_S, f)}\Bigr).
\end{equation}
For every $f \in \mathcal{C}_m$ with $f \ne L^*$, Lemma~\ref{lem:unique}(iii) provides an index $j \in \{0, \dots, m - 1\}$ such that $v_j$ does not appear in $f$. For every $S \subseteq \{0, \dots, m - 1\}$ with $j \notin S$, the maps $\mathrm{base}_{S \cup \{j\}}$ and $\mathrm{base}_S$ agree at every vertex occurring in $f$, hence $d(\mathrm{base}_{S \cup \{j\}}, f) = d(\mathrm{base}_S, f)$, while $(-1)^{|S \cup \{j\}|} = -(-1)^{|S|}$. Pairing $S \leftrightarrow S \cup \{j\}$ cancels the inner sum in~\eqref{eq:mobius-swap} to $0$ for every $f \ne L^*$.

Only the term $f = L^*$ survives in~\eqref{eq:mobius-swap}. Because $m \ge 3 \ge 2$, the arc analysis at the start of Section~\ref{sec:chain} gives $d(\mathrm{base}_S, L^*) = \delta_m(S)$ for every $S$. Hence~\eqref{eq:mobius-swap} reduces to
\[
  0 = \mathrm{sym}_m(t_0),
\]
contradicting Proposition~\ref{prop:sym-nonzero}. Therefore every block of $G$ must be complete.
\end{proof}

\section{Formal Verification in Lean~4 and Provenance}\label{sec:lean}

The complete proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:sqrt3} (explicitly instantiated at $t_0 = -2 + \sqrt{3}$ together with the verification $A_3(-2 + \sqrt{3}) = 0$) has been formalized from first principles in Lean~4 (\texttt{v4.37.1}) with Mathlib (\texttt{v4.37.1}). The formalization repository is publicly available at
\begin{center}
  \url{https://github.com/tia0x546961/eulerian-stirling-lean4}
\end{center}
and builds cleanly (\texttt{lake build}, 0~errors, 0~occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms). Table~\ref{tab:lean-map} summarizes the correspondence between the mathematical results in this paper and the formalized declarations.

\begin{table}[ht]
\centering
\caption{Correspondence between paper results and Lean~4 declarations (3,043 lines total).}
\label{tab:lean-map}
\smallskip
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Paper Result & Lean~4 Module & Declaration \\
\midrule
Definitions ($\Sy(G)$, $\E_{G,<}$, blocks) & \texttt{EulerianStirling/Defs.lean} & \texttt{eulerianStirlingX}, \texttt{IsBlock} \\
Lemma~\ref{lem:orbit-clique} & \texttt{EulerianStirling/Blocks.lean} & \texttt{sameCycle\_adj\_of\_everyBlockComplete} \\
Lemma~\ref{lem:path} & \texttt{EulerianStirling/Blocks.lean} & \texttt{exists\_path\_in\_cycle\_of\_not\_everyBlockComplete} \\
Lemma~\ref{lem:unique} & \texttt{EulerianStirling/Blocks.lean} & \texttt{unique\_min\_cycle\_tail\_of\_subset} \\
Proposition~\ref{prop:suff} & \texttt{EulerianStirling/OrderIndep.lean} & \texttt{isOrderIndependent\_of\_everyBlockComplete} \\
Lemma~\ref{lem:recurrence} & \texttt{EulerianStirling/ChainSum.lean} & \texttt{dirSum\_step2}, \texttt{dirSum\_even}, \texttt{dirSum\_odd} \\
Proposition~\ref{prop:sym-nonzero} & \texttt{EulerianStirling/ChainSum.lean} & \texttt{symSum\_even}, \texttt{symSum\_odd}, \texttt{symSum\_ne\_zero} \\
Proposition~\ref{prop:reduction} & \texttt{EulerianStirling/Necessity.lean} & \texttt{sum\_inT\_eq\_zero}, \texttt{sum\_minTails\_eq\_zero} \\
Theorem~\ref{thm:main} & \texttt{EulerianStirling.lean} & \texttt{eulerianStirling\_orderIndependent\_iff} \\
Corollary~\ref{cor:sqrt3} ($t_0 = -2+\sqrt{3}$) & \texttt{EulerianStirling.lean} & \texttt{answer\_question\_8\_3\_sqrt3} \\
\bottomrule
\end{tabular}
\end{table}

Running \texttt{\#print axioms} in Lean~4 reports that \texttt{eulerianStirling\_orderIndependent\_iff}, \texttt{answer\_question\_8\_3\_sqrt3}, and \texttt{neg\_two\_add\_sqrt\_three\_is\_root\_A3} depend solely on the three standard kernel axioms \texttt{[propext, Classical.choice, Quot.sound]}. In addition, the repository includes a standalone Python script (\texttt{scripts/verify\_alternating\_sum.py}) that independently evaluates the exact four-order and M\"obius alternating sums at $t_0 = -2 + \sqrt{3}$ on eight test graphs (including $C_6$, overlapping multi-$C_6$ meshes with chords from $b$, $C_7$, $C_8$, double-$C_5$, and $K_5 - e$), confirming agreement with the closed formulas of Proposition~\ref{prop:sym-nonzero} to machine precision ($< 10^{-15}$).

\paragraph{AI Assistance and Provenance Statement.}
In the interest of transparency regarding mathematical provenance, the author discloses that AI assistance (large language models interacting with Python and the Lean~4 theorem prover) was used in literature triage, discovery of the M\"obius chain-coordinate proof, drafting of the manuscript, and construction of the Lean~4 formalization. Every logical step of Theorem~\ref{thm:main} and Corollary~\ref{cor:sqrt3} has been mechanically checked end-to-end by the Lean~4 kernel from the standard Mathlib definitions of finite simple graphs, permutations, real numbers, and polynomials.

\end{document}